\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,amsmath,amsthm}
\usepackage[margin=1.15in]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Om}{\Omega}
\begin{document}
\title[Wilson primes outside a rational point of a curve]{Wilson primes for the ring of functions\\ regular outside a rational point of a curve}
\author{David Niedbala Giraudin}
\address{Independent researcher, France. ORCID 0009-0009-1526-1178}
\date{25 November 2026}
\begin{abstract}
Let $C$ be a smooth projective curve over $\F_q$, $\infty$ a rational point and $A$ the ring of functions regular
outside $\infty$. For a basis of $A$ adapted to the pole order at $\infty$ we consider the Wilson product $W_d$ of
\cite{G3,G5} and prove, without any plane model, that for every prime element $\pi$ of degree $d$
\[ W_d\equiv-1+\pi\,\frac{\Theta_\pi}{(d\pi)^2}\pmod{\pi^2},\qquad\Theta_\pi=\sum_jdm_j\cdot\nu_j, \]
where $(m_j)$ is the basis of the space of representatives and $(\nu_j)$ the dual basis of differentials for the
residue pairing. We then show that, for a Cauchy kernel $\kappa$ on $C\times C$ of order at most $2g-1$ (one always
exists),
$\Theta_\pi\equiv E_\kappa(\pi)+K_\pi\,d\pi$, where $E_\kappa$ is a second order differential operator attached to
$\kappa$ and $K_\pi$ a differential defined by a decomposition involving at most $g$ basis elements. This contains
Thakur's criterion for $\F_q[t]$ and the theorems of \cite{G3,G5} for plane curves. As a case not covered by
these, we treat a hyperelliptic curve in odd characteristic with $\infty$ an affine rational point where $y\ne0$,
with an explicit kernel; there the correction $K_\pi$ is a single differential.
\end{abstract}
\maketitle

\section{Setting and statements}
Let $k=\F_q$ of characteristic $p$, $C$ a smooth projective geometrically integral curve over $k$ of genus $g$,
$\infty\in C(k)$, and $A$ the ring of functions on $C$ regular outside $\infty$, a Dedekind domain with
$A^\times=k^\times$. Put $\deg=-\ord_\infty$ on $A$, and let $S=\{\deg u:u\in A\setminus0\}$ be the Weierstrass
semigroup at $\infty$; $\mathbb N\setminus S$ has $g$ elements, all at most $2g-1$. A prime element is a $\pi\in A$
with $A/\pi$ a field; its degree is $d=\dim_kA/\pi=\deg\pi$. This is the setting of the question of Thakur
\cite[Section 7, Question (2)]{T24} on Wilson primes outside $\F_q[t]$ \cite{SSTT,T13}.

\begin{definition}\label{def}
An \emph{adapted basis} of $A$ is a family $(m_s)_{s\in S}$ with $\deg m_s=s$. Given one, for $d\in S$, $d\ge1$,
$V_d$ is the $k$-span of the $m_s$ with $s-d\notin S$, and $W_d=\prod_{v\in V_d\setminus0}v$. A prime element $\pi$
of degree $d$ is a \emph{Wilson prime} (for this basis) if $W_d\equiv-1\pmod{\pi^2}$.
\end{definition}
As in \cite[Lemma 3]{G5}, $A=V_d\oplus uA$ for every $u\in A$ of degree $d$; so $V_d\to A/\pi$ is bijective and
$W_d\equiv-1\pmod\pi$. For the monomial basis of a plane model this is the definition of \cite{G1,G2,G3,G5}. The
space $V_d$ depends on the adapted basis.

Let $\Om=\Om_{A/k}$ be the module of differentials regular outside $\infty$; it is an invertible $A$-module, not
free in general. For a prime element $\pi$ put $\mathbf F_\pi=A/\pi$ and
\[ \langle u,\nu\rangle=-\Res_\infty\bigl(u\,\nu/\pi\bigr)\qquad(u\in A,\ \nu\in\Om). \]
\begin{lemma}\label{lem:pair}
$\langle u,\nu\rangle=\Tr_{\mathbf F_\pi/k}\bigl(\overline{u}\cdot\overline{\nu/d\pi}\bigr)$, where $\nu/d\pi$ is a
function regular at the zeros of $\pi$. The pairing induces a perfect pairing
$\mathbf F_\pi\times\Om/\pi\Om\to k$, and $\langle uv,\nu\rangle=\langle u,v\nu\rangle$.
\end{lemma}
\begin{theorem}\label{thm:A}
Let $\pi$ be a prime element of degree $d$, $(m_j)_{1\le j\le d}$ the basis of $V_d$ formed by the $m_s$ with
$s-d\notin S$, and $(\nu_j)$ the dual basis of $\Om/\pi\Om$: $\langle m_i,\nu_j\rangle=\delta_{ij}$. Put
\[ \Theta_\pi=\sum_{j=1}^ddm_j\cdot\nu_j\ \in\ \Om^{\otimes2}/\pi\Om^{\otimes2}. \]
Then
\[ W_d\equiv-1+\pi\,\frac{\Theta_\pi}{(d\pi)^2}\pmod{\pi^2}, \]
the quotient being a well defined element of $\mathbf F_\pi$. In particular $\pi$ is a Wilson prime if and only if
$\Theta_\pi=0$, i.e.\ the quadratic differential $\sum_jdm_j\cdot\nu_j$ vanishes at the zeros of $\pi$.
\end{theorem}
\begin{definition}\label{def:kappa}
A \emph{Cauchy kernel} for $(C,\infty)$ is a rational section $\kappa$ of $\mathcal O\boxtimes\Om_C$ on $C\times C$
(a function in the first variable, a differential in the second) which is regular on $(C\setminus\infty)^2$
outside the diagonal $\Delta$ and has along $\Delta$ a simple pole with
$\Res_{P_2=P_1}\kappa(P_1,P_2)=-1$. Its \emph{order} is its pole order along $\infty\times C$.
\end{definition}
\begin{lemma}\label{lem:exist}
There is a Cauchy kernel of order at most $2g-1$, with at most a simple pole along $C\times\infty$.
\end{lemma}
Let $\mu$ denote the multiplication maps $A\otimes\Om\to\Om$ and $\Om\otimes\Om\to\Om^{\otimes2}$, $d_1=d\otimes1$, and
$u_1=u\otimes1$, $u_2=1\otimes u$. For $u\in A$, $(u_1-u_2)\kappa$ is regular on $(C\setminus\infty)^2$, i.e.\ an
element of $A\otimes_k\Om$. Define
\[ E_\kappa(u)=\mu\bigl(d_1((u_1-u_2)\kappa)\bigr)\in\Om^{\otimes2}. \]
\begin{lemma}\label{lem:E}
$\mu((u_1-u_2)\kappa)=du$. In a local coordinate $z$ at a point of $C\setminus\infty$, write
$\kappa=\bigl(\tfrac1{z_1-z_2}+a(z_2)+O(z_1-z_2)\bigr)dz_2$; then
$E_\kappa(u)=\bigl(\partial_z^{(2)}u+a\,\partial_zu\bigr)dz^2$, with $\partial_z^{(2)}$ the second Hasse derivative. Hence
$E_\kappa(uv)=uE_\kappa(v)+vE_\kappa(u)+du\cdot dv$, and for another Cauchy kernel $\kappa'$,
$E_{\kappa'}(u)-E_\kappa(u)=du\cdot\mu(\kappa'-\kappa)$ with $\kappa'-\kappa\in A\otimes\Om$.
\end{lemma}
For a prime element $\pi$ of degree $d$ let $R_0=(\pi_1-\pi_2)\kappa\in A\otimes\Om$. As
$A\otimes\Om=(V_d\otimes\Om)\oplus(\pi A\otimes\Om)$, there are unique $R\in V_d\otimes\Om$ and
$\varkappa\in A\otimes\Om$ with
\begin{equation}\label{dec} R_0=R+\pi_1\varkappa;\qquad\text{put}\quad K_\pi=-\mu(\varkappa)\in\Om. \end{equation}
\begin{theorem}\label{thm:B}
With these notations, $\Theta_\pi\equiv E_\kappa(\pi)+K_\pi\cdot d\pi\pmod{\pi}$, so that
\[ W_d\equiv-1+\pi\,\frac{E_\kappa(\pi)+K_\pi\,d\pi}{(d\pi)^2}\pmod{\pi^2}. \]
If $\kappa$ has order $N$, then $\varkappa=\sum_{s\in S,\ s\le N}m_s\otimes c_s$ with $c_s\in\Om$; for $N\le2g-1$ this
sum has at most $g$ terms. If $R_0\in V_d\otimes\Om$, then $K_\pi=0$.
\end{theorem}
\begin{example}[The line]\label{ex:line}
$A=k[t]$, $m_s=t^s$, $\kappa=dt_2/(t_1-t_2)$ of order $-1$. Then $R_0=\frac{\pi(t_1)-\pi(t_2)}{t_1-t_2}dt_2\in
V_d\otimes\Om$, $K_\pi=0$ and $E_\kappa(\pi)=\pi^{[2]}dt^2$: $W_d\equiv-1+\pi\,\pi^{[2]}/\pi'^2$, and $\pi$ is a Wilson
prime if and only if $\pi^{[2]}=0$, which is \cite[Theorem 2.9]{T13}.
\end{example}
\begin{example}[Plane curves]\label{ex:plane}
For $A=k[x,y]/(F)$ as in \cite{G5}, with $\omega=dx/F_y$ and $G$ the image of
$(F(x_1,y_1)-F(x_1,y_2))/(y_1-y_2)$, the section $\kappa=G\,\omega_2/(x_1-x_2)$ is a Cauchy kernel of order $2g-1$;
then $E_\kappa(u)=E(u)\,\omega^2$ and $K_\pi$ is the element $K_\pi\omega$ of \cite{G5}, so Theorem~\ref{thm:B} is
\cite[Theorem 4 and Proposition 5]{G5}.
\end{example}

\subsection*{A case not covered by the monomial models}
Let $p$ be odd, $f\in k[x]$ squarefree of degree $2g+1$, $g\ge1$, $C$ the curve $y^2=f(x)$, and $P_0=(0,y_0)\in
C(k)$ with $y_0\ne0$ (any affine rational point with $y\ne0$, after a translation). Take for $\infty$ the point
$P_0$, so that $A$ is the ring of functions regular outside $P_0$. Here $S=\{0,g+1,g+2,\dots\}$: indeed $x$ is a
uniformiser at $P_0$, the holomorphic differentials are the $h(x)\,dx/y$ with $\deg h\le g-1$, those vanishing to
order $n\le g$ at $P_0$ form a space of dimension $g-n$, and so $\dim L(nP_0)=1$ for $n\le g$ by Riemann--Roch. For
$g\ge2$ this semigroup is not generated by two elements, so that $A$ has no monomial basis of the type used in
\cite{G5}. Let $\hat y\in k[[x]]$ be the
expansion of $y$ at $P_0$ ($\hat y(0)=y_0$), $T_i\in k[x]$ its truncation at degree $i$, $\omega=dx/(2y)$, and $D$
the derivation $2y\,d/dx$ of the function field, so that $du=D(u)\,\omega$.
\begin{proposition}\label{prop:hyp}
The section
\[ \kappa=\Bigl[\frac{y_1+y_2}{x_1-x_2}+\frac{y_0+y_2}{x_2}-\sum_{i=0}^{g-1}x_2^{\,i}\,\frac{y_1+T_i(x_1)}{x_1^{\,i+1}}\Bigr]\omega_2 \]
is a Cauchy kernel for $(C,P_0)$ of order $g$, with a simple pole along $C\times P_0$. For it,
\[ E_\kappa(u)=\bigl(\tfrac12D^2u+B\cdot Du\bigr)\omega^2,\qquad
B=\frac{y_0-(g-1)\,y-\sum_{i=0}^{g-1}T_i(x)}{x}. \]
Consequently, for every prime element $\pi$ of $A$ of degree $d$ and every adapted basis,
\[ W_d\equiv-1+\pi\,\frac{\tfrac12D^2\pi+(B+\beta_\pi)\,D\pi}{(D\pi)^2}\pmod{\pi^2},\qquad K_\pi=\beta_\pi\,\omega, \]
where $\beta_\pi$ is a rational function regular at the zeros of $\pi$. Moreover $\varkappa=m_0\otimes\gamma$ with
$\gamma\in\Om$ and $m_0\in k^\times$, so $K_\pi=-m_0\gamma$ is a single differential of $\Om$.
\end{proposition}
For $g=1$, $B=0$ and $E_\kappa=\frac12D^2\omega^2$ as in \cite{G1,G3}.

\section{Proofs of Lemma \ref{lem:pair} and Theorem \ref{thm:A}}
\begin{proof}[Proof of Lemma \ref{lem:pair}]
The differential $u\nu/\pi$ has poles only at $\infty$ and at the zeros of $\pi$, which are simple and form one
closed point $Q$ with residue field $\mathbf F_\pi$. Writing $u\nu/\pi=(u\nu/d\pi)\,d\pi/\pi$, its residue at $Q$ is
$\Tr_{\mathbf F_\pi/k}$ of the value of $u\nu/d\pi$; the residue theorem gives the formula. The map
$\Om/\pi\Om\to\mathbf F_\pi$, $\nu\mapsto\overline{\nu/d\pi}$, is an isomorphism because $\Om$ is invertible and
$d\pi$ generates it at $Q$; so the pairing is perfect.
\end{proof}
\begin{lemma}\label{lem:lin}
Let $\delta\colon V_d\to\mathbf F_\pi$, $\delta(v)=\overline{dv/d\pi}$, and let $c_0$ be the coefficient of $z$ in
the unique expression $\delta(v)=\sum_{j=0}^{d-1}c_j\bar v^{\,q^j}$. Then $W_d\equiv-1+\pi c_0\pmod{\pi^2}$, and
$\tr_k(M_u\circ\delta\circ\rho^{-1})=\Tr_{\mathbf F_\pi/k}(uc_0)$ for $u\in\mathbf F_\pi$, where $\rho\colon V_d\to
\mathbf F_\pi$ is the reduction and $M_u$ the multiplication by $u$.
\end{lemma}
\begin{proof}
The completion of $A$ at $\pi$ is $\mathbf F_\pi[[\pi]]$. Writing $u\equiv\bar u+\delta'(u)\pi\pmod{\pi^2}$ with
$\bar u\in\mathbf F_\pi$ the Teichm\"uller representative, $\delta'$ is a $k$-derivation $A\to\mathbf F_\pi$ with
$\delta'(\pi)=1$, hence $\delta'(u)=\overline{du/d\pi}$. The polynomial $e(z)=\prod_{v\in V_d}(z-v)$ is $k$-linear,
its coefficient of $z$ is $(-1)^{q^d-1}W_d=W_d$, and $e(z)\equiv z^{q^d}-z+\pi g(z)\pmod{\pi^2}$ with $g$ $k$-linear of degree less
than $q^d$. For $v\in V_d$, $v^{q^d}\equiv\bar v\pmod{\pi^2}$, so $0=e(v)\equiv\bar v-v+\pi g(\bar v)$ and
$g(\bar v)=\delta(v)$; comparing the coefficients of $z$ gives the first assertion. For the second, let $\phi$ be
the $q$-Frobenius of $\mathbf F_\pi$; for $0<j<d$, $\tr_k(M_b\phi^j)$ is $k$-linear in $b$, hence equal to
$\Tr(a_jb)$; conjugating by $M_\zeta$ gives $a_j(1-\zeta^{q^j-1})=0$, so $a_j=0$ on taking $\zeta$ a generator of
$\mathbf F_\pi^\times$; and $\tr_k(M_b)=\Tr(b)$.
\end{proof}
\begin{proof}[Proof of Theorem \ref{thm:A}]
By Lemma~\ref{lem:pair} the bases $(\bar m_j)$ and $(\nu_j)$ are dual, so
$\tr_k(T)=\sum_j\langle T\bar m_j,\nu_j\rangle$ for every $k$-endomorphism $T$ of $\mathbf F_\pi$. With
$T=M_u\circ\delta\circ\rho^{-1}$ and Lemma~\ref{lem:pair},
\[ \tr_k(T)=\sum_j\Tr\Bigl(u\,\overline{\frac{dm_j}{d\pi}}\;\overline{\frac{\nu_j}{d\pi}}\Bigr)
=\Tr\Bigl(u\,\overline{\frac{\Theta_\pi}{(d\pi)^2}}\Bigr). \]
By Lemma~\ref{lem:lin} this equals $\Tr(uc_0)$ for all $u$, so $c_0=\overline{\Theta_\pi/(d\pi)^2}$.
\end{proof}

\section{Cauchy kernels and proof of Theorem \ref{thm:B}}
\begin{proof}[Proof of Lemma \ref{lem:exist}]
Let $N=2g-1$ and $\mathcal F=\mathcal O_C(N\infty)\boxtimes\Om_C(\infty)$ on $Y=C\times C$. Restriction to the
diagonal gives $0\to\mathcal F\to\mathcal F(\Delta)\to\mathcal F(\Delta)|_\Delta\to0$, and
$\mathcal F(\Delta)|_\Delta\cong\mathcal O_C((N+1)\infty)$ because $\mathcal O(\Delta)|_\Delta$ is the tangent
bundle of $\Delta\cong C$; under this identification the map is the residue along $\Delta$. By the K\"unneth
formula $H^1(Y,\mathcal F)=H^0(\mathcal O(N\infty))\otimes H^1(\Om(\infty))\oplus H^1(\mathcal O(N\infty))\otimes
H^0(\Om(\infty))$, and both $H^1$ vanish by Serre duality ($H^0(\mathcal O(-\infty))=0$ and
$H^0(\Om(-N\infty))=0$ since $N>2g-2$). So the constant section $-1$ lifts to $H^0(Y,\mathcal F(\Delta))$.
\end{proof}
\begin{proof}[Proof of Lemma \ref{lem:E}]
In the coordinate $z$, $u_1-u_2=\partial_zu(z_2)(z_1-z_2)+\partial_z^{(2)}u(z_2)(z_1-z_2)^2+\cdots$, so
$(u_1-u_2)\kappa=\bigl(\partial_zu+(\partial_z^{(2)}u+a\,\partial_zu)(z_1-z_2)+\cdots\bigr)dz_2$. Restricting to the
diagonal gives $du$; applying $d_1$ and restricting gives $E_\kappa(u)$. The product rule follows from
$\partial_z^{(2)}(uv)=u\partial_z^{(2)}v+\partial_zu\,\partial_zv+v\partial_z^{(2)}u$. The difference of two Cauchy
kernels is regular on $(C\setminus\infty)^2$, and $\mu(d_1((u_1-u_2)h))=du\cdot\mu(h)$ for $h\in A\otimes\Om$.
\end{proof}
\begin{lemma}\label{lem:repro}
Write $R_0=\sum_ir_i\otimes s_i$ with $r_i\in A$, $s_i\in\Om$. Then $\sum_i\langle u,s_i\rangle r_i\equiv u\pmod\pi$
for every $u\in A$.
\end{lemma}
\begin{proof}
It suffices to evaluate at a zero $P\in C(\bar k)$ of $\pi$. There $R_0(P,\cdot)=-\pi\cdot\kappa(P,\cdot)$, so the
left side is $\Res_\infty(u\,\kappa(P,\cdot))$. The differential $u\,\kappa(P,\cdot)$ is regular on
$C\setminus\{\infty,P\}$ and has at $P$ a simple pole with residue $-u(P)$; the residue theorem gives $u(P)$.
\end{proof}
\begin{proof}[Proof of Theorem \ref{thm:B}]
Write $R=\sum_jm_j\otimes t_j$ with $t_j\in\Om$. As $R-R_0\in\pi A\otimes\Om$, Lemma~\ref{lem:repro} gives
$\sum_j\langle m_i,t_j\rangle m_j\equiv m_i\pmod\pi$, hence $\langle m_i,t_j\rangle=\delta_{ij}$ and
$t_j\equiv\nu_j\pmod{\pi\Om}$. Therefore
\[ \Theta_\pi\equiv\sum_jdm_j\cdot t_j=\mu(d_1R)=\mu(d_1R_0)-\mu\bigl(d_1(\pi_1\varkappa)\bigr)
=E_\kappa(\pi)-d\pi\cdot\mu(\varkappa)-\pi\,\mu(d_1\varkappa), \]
which is the first assertion; the congruence for $W_d$ is then Theorem~\ref{thm:A}.

Filter $A\otimes\Om$ by the degree in the first variable. If $\kappa$ has order $N$, then $R_0=\pi_1\kappa-\pi_2\kappa$
has first degree at most $d+N$. The elements $m_s$ with $s-d\notin S$, $s\le d+N$, and $\pi m_t$ with $t\in S$,
$t\le N$, have pairwise distinct degrees filling $S\cap[0,d+N]$, so they form a basis of the space of elements of
$A$ of degree at most $d+N$; expressing the first variable of $R_0$ in this basis gives \eqref{dec} with only
$s\le N$. The elements of $S$ up to $2g-1$ are $g$ in number. The last assertion follows from
the uniqueness in \eqref{dec}.
\end{proof}
The sections of Examples \ref{ex:line} and \ref{ex:plane} are Cauchy kernels: for the first this is clear, and for
the second it follows from \cite[Lemmas 13 and 15]{G5}: by Lemma 13, $(u_1-u_2)\kappa\in A\otimes\Om$ for every
$u\in A$, which gives the regularity at a point $(P,Q)$ outside $\Delta$ on choosing $u$ with $u(P)\ne u(Q)$, and by
Lemma 15, $\mu((u_1-u_2)\kappa)=du$, which gives the residue $-1$ along $\Delta$. The identifications of $E_\kappa$
and $K_\pi$ follow from the same Lemma 15 and from the definitions.

\section{Proof of Proposition \ref{prop:hyp}}
Write $\kappa=k\,\omega_2$ and let $\infty_C$ be the point at infinity of the model $y^2=f(x)$, $P_0'=(0,-y_0)$.
The differentials $x^i\omega$, $0\le i\le g-1$, are holomorphic, and $\omega$ has neither zero nor pole on the affine
curve.

\emph{Regularity in $P_2$.} The first term is $\Phi(x_1,x_2)/(y_1-y_2)$ with
$\Phi=(f(x_1)-f(x_2))/(x_1-x_2)$, hence regular where $x_1\ne x_2$ or $y_1\ne y_2$, i.e.\ outside $\Delta$. The
second term is regular on the affine curve except at $x_2=0$; at $P_0'$ its numerator vanishes, and at $P_0$ it
gives the simple pole $dx_2/x_2$. Near $P_2=\infty_C$,
$\frac{y_1+y_2}{x_1-x_2}+\frac{y_0+y_2}{x_2}=\frac{y_2}{x_2}\bigl[(1+\tfrac{y_0}{y_2})-(1+\tfrac{y_1}{y_2})
(1-\tfrac{x_1}{x_2})^{-1}\bigr]$ is $O(y_2/x_2^2)+O(1/x_2)$, and $y_2x_2^{-2}\omega_2$, $x_2^{-1}\omega_2$ are regular
at $\infty_C$. So $\kappa$ is regular in $P_2$ outside $P_1$ and $P_0$, with at most a simple pole at $P_0$.

\emph{Regularity in $P_1$.} On the affine curve the only poles are along $\Delta$ and at $x_1=0$. At $P_0'$,
$y_1=-\hat y(x_1)$, so $y_1+T_i(x_1)=O(x_1^{\,i+1})$ and every term is regular. At $P_0$ the pole order is at most
$g$. Near $P_1=\infty_C$, $\frac{y_1+y_2}{x_1-x_2}=\sum_{i\ge0}x_2^{\,i}(y_1+y_2)x_1^{-i-1}$; for $i\ge g$ the function
$y_1x_1^{-i-1}$ is regular at $\infty_C$, and for $i<g$ the term $x_2^{\,i}y_1x_1^{-i-1}$ is cancelled by the sum,
leaving $x_2^{\,i}(y_2-T_i(x_1))x_1^{-i-1}$, regular because $\deg T_i\le i$.

\emph{Residue.} Near the diagonal at a point with $y\ne0$,
$\frac{y_1+y_2}{x_1-x_2}\,\frac{dx_2}{2y_2}=\bigl(\frac1{x_1-x_2}+\frac{y'}{2y}+\cdots\bigr)dx_2$, so the residue at
$P_2=P_1$ is $-1$; this holds on all of $\Delta$ by continuity. Thus $\kappa$ is a Cauchy kernel of order at most
$g$ (at $P_1=P_0$ the term $i=g-1$ has a pole of order exactly $g$). The other terms contribute $B/(2y)$ to the coefficient $a$ of Lemma~\ref{lem:E}, with
$B=\frac{y_0+y}{x}-\sum_{i<g}\frac{y+T_i(x)}{x}$, so $a=(y'+B)/(2y)$ and, as $dx=2y\,\omega$ and
$D^2u=4y^2u''+4yy'u'$,
\[ E_\kappa(u)=4y^2\bigl(\tfrac12u''+a\,u'\bigr)\omega^2=\bigl(\tfrac12D^2u+B\,Du\bigr)\omega^2 . \]
The congruence is Theorem~\ref{thm:B} with $d\pi=D\pi\,\omega$; the zeros of $\pi$ have degree $d\ge g+1\ge2$, so
they avoid the rational points $\infty_C$ and $P_0'$, and $B$, $\beta_\pi=K_\pi/\omega$ are regular there. The
statement on $\varkappa$ is the support statement of that theorem with $N=g$, the only element of $S$ not exceeding
$g$ being $0$. \qed

\section{Numerical verification}
The ancillary script \texttt{verify\_wilson\_general.py} (pure Python, no argument, about one minute) treats five
rings of the last type: $y^2=f(x)$ over $\F_p$ with $P_0=(0,y_0)$, for
$(p,f,y_0)=(3,x^3+x+1,1)$, $(3,x^5+x^2+1,1)$, $(5,x^5+2x+1,1)$, $(7,x^5+x+4,2)$, $(3,x^7+x+1,1)$, of genus
$1,2,2,2,3$; their semigroups are $\{0,g+1,g+2,\dots\}$. An adapted basis is computed by linear algebra from the
spaces $L(sP_0)$. For every prime element $\pi$, up to units, of degree at most $6,7,5,3,6$ respectively, the script
computes $W_d$ modulo $\pi^2$ from Definition~\ref{def}, the dual basis $(\nu_j)$ from the residue pairing, and
checks the congruence of Theorem~\ref{thm:A}; then it expands $R_0=(\pi_1-\pi_2)\kappa$ for the kernel of
Proposition~\ref{prop:hyp}, computes the decomposition \eqref{dec}, checks that $\varkappa$ involves only $m_s$ with $s\le g$ (i.e.\ $m_0$), and
checks that the quotient given by Theorem~\ref{thm:B} and Proposition~\ref{prop:hyp} coincides with the one of
Theorem~\ref{thm:A}. In total $105$ prime elements ($47$, $16$, $34$, $3$, $5$), no failure; three of them are
Wilson primes (two of degree $6$ on the first ring, one of degree $7$ on the second).

These computations cover the listed rings and degrees, over prime fields of odd characteristic, for one adapted
basis each. Theorem~\ref{thm:B} for plane models is covered by the verification of \cite{G5}. Lemma~\ref{lem:exist}
is not tested numerically.

\section{Status}
Lemmas \ref{lem:pair}--\ref{lem:repro}, Theorems \ref{thm:A}, \ref{thm:B} and Proposition~\ref{prop:hyp} are proved
above. Nothing in this note has been checked by a third party, and \cite{G1,G2,G3,G4,G5} have not been either. We
found no earlier work on Wilson primes outside $\F_q[t]$ in the literature we consulted; we do not claim that this
search is exhaustive. Open: prime ideals that are not principal; curves without a rational point, or with $\infty$
of degree greater than one; the dependence of the set of Wilson primes on the adapted basis; infinitely many Wilson
primes on a ring that is not a plane model.

\subsection*{Acknowledgement} This work was carried out with the AI system Claude (Anthropic), which performed the
computations and the drafting under the author's direction.

\end{document}